\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{microtype}
\usepackage{mathtools,amssymb}
\usepackage{xcolor}
\definecolor{linkblue}{rgb}{0,0,0.55}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{
  pdftitle={Balanced additive complements with bounded representation functions},
  pdfauthor={Will Howe; Grant Huffman; Jensen Kohlmeyer; Liam Kruer},
  pdfsubject={A counterexample to Erdos Problem 1145},
  pdfkeywords={additive complements, representation functions, Erdos-Sarkozy conjecture}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\N}{\mathbb N}
\newcommand{\Nzero}{\mathbb N_0}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PA}{P^A}
\newcommand{\PB}{P^B}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\rAB}{r_{A,B}}

\newcommand{\Needspace}[1]{%
  \par\begingroup
  \dimen0=#1\relax
  \dimen2=\pagegoal
  \advance\dimen2 by -\pagetotal
  \ifdim\dimen0>\dimen2\newpage\fi
  \endgroup}
\allowdisplaybreaks[1]

\title[Balanced additive complements]{Balanced additive complements with\\
bounded representation functions}
\author[W. Howe]{Will Howe}
\author[G. Huffman]{Grant Huffman}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\author[L. Kruer]{Liam Kruer}
\date{November 2026}
\thanks{Email addresses:
\href{mailto:howew@purdue.edu}{\texttt{howew@purdue.edu}} (Will Howe),
\href{mailto:huffma97@purdue.edu}{\texttt{huffma97@purdue.edu}} (Grant Huffman),
\href{mailto:jenwin@purdue.edu}{\texttt{jenwin@purdue.edu}} (Jensen Kohlmeyer),
\href{mailto:kruerl@purdue.edu}{\texttt{kruerl@purdue.edu}} (Liam Kruer).}

\begin{document}
\begin{abstract}
We construct infinite sets $A=\{a_1<a_2<\cdots\}$ and
$B=\{b_1<b_2<\cdots\}$ of positive integers such that
$|a_i-b_i|\leq 5\sqrt{b_i}$ for every $i$, every integer at least $16384$
belongs to $A+B$, and the number of ordered representations of any integer
as $a+b$, with $a\in A$ and $b\in B$, is at most $47005$.
In particular, $a_i/b_i\to1$, giving a negative answer to a conjecture of
Erd\H{o}s and S\'ark\"ozy. The construction uses two nested prime-power
scales and a uniform residue bound for the entire union of earlier blocks.
A local cardinality matching preserves the points needed for coverage and
provides the required control of the increasing enumerations.
\end{abstract}
\maketitle

\section{Introduction}

For sets $A,B\subseteq\N=\{1,2,\ldots\}$, define their sumset and ordered
representation function by
\[
 A+B=\{a+b:a\in A,\ b\in B\},\qquad
 \rAB(n)=\#\{(a,b)\in A\times B:a+b=n\}.
\]
Erd\H{o}s and S\'ark\"ozy asked whether, for infinite $A,B$ and some
$N\geq1$,
\begin{equation}\label{eq:question}
 \frac{a_i}{b_i}\longrightarrow1,
 \qquad A+B\supseteq [N,\infty)\cap\Z
 \quad\Longrightarrow\quad
 \limsup_{n\to\infty}\rAB(n)=\infty,
\end{equation}
where $a_i$ and $b_i$ are the increasing enumerations of $A$ and $B$.
The question appears as Problem~1.17 in the 1999 collection
\cite{favorite} and as Problem~1145 in \cite{erdos1145}.

\begin{theorem}\label{thm:main}
There are infinite sets $A=\{a_1<a_2<\cdots\}$ and
$B=\{b_1<b_2<\cdots\}$ of positive integers satisfying
\begin{align}
 |a_i-b_i|&\leq 5\sqrt{b_i} &&(i\geq1),\label{eq:rank}\\
 [16384,\infty)\cap\Z&\subseteq A+B,\label{eq:cover}\\
 \rAB(n)&\leq47005 &&(n\in\Z).\label{eq:bound}
\end{align}
Consequently the implication in \eqref{eq:question} is false.
\end{theorem}

The construction proceeds through finite blocks whose elements have size
comparable to the square of their scale. Geometric block constructions and
matched local configurations for this problem were considered in the public
notes \cite{squarenotes,pathnotes}. Here we maintain a residue-class bound
for the full union of preceding blocks. Powers of two control one component
and powers of three control the other. The resulting invariant bounds all
mixed representations at a fixed maximal scale simultaneously.

\section{Scales and residue bounds}

Fix
\begin{equation}\label{eq:constants}
 H=260,\qquad L=H+1=261,\qquad M=3L=783,\qquad K=2M+1=1567.
\end{equation}
For $k\geq3$, put $q_k=3^k$ and let $p_k$ be the least power of two
greater than $q_k$. Since distinct positive powers of two and three are
unequal,
\begin{equation}\label{eq:scales}
 q_k<p_k<2q_k,\qquad q_{k+1}=3q_k,\qquad
 p_{k+1}=d_kp_k,\quad d_k\in\{2,4\}.
\end{equation}
Indeed, $p_k<3q_k<4p_k$, so the next selected power of two is either
$2p_k$ or $4p_k$. In particular, $p_3=32$, $q_3=27$, and
$\gcd(p_i,q_j)=1$ for all $i,j\geq3$. Each of the two modulus sequences
is nested under divisibility.

For a finite set $S\subseteq\Z$ and a positive integer $m$, write
\[
 \rho_m(S;r)=\#\{x\in S:x\equiv r\pmod m\}.
\]
At stage $k$, the preceding blocks will have unions
\[
 \PA_k=\bigcup_{3\leq j<k}A_j,\qquad
 \PB_k=\bigcup_{3\leq j<k}B_j.
\]
The induction maintains
\begin{equation}\label{eq:invariant}
 \rho_{q_k}(\PA_k;r)\leq K,
 \qquad
 \rho_{p_k}(\PB_k;r)\leq K
 \qquad(r\in\Z).
\end{equation}

\begin{lemma}\label{lem:safety}
Let $m,m'$ be positive integers with $m\mid m'$, and suppose
$\rho_m(S;r)\leq K$ for every $r$.
Call a residue class modulo $m'$ safe if it contains at most
$K-M=784$ elements of $S$.
Each residue class modulo $m$ contains at most one unsafe class modulo $m'$.
Moreover, if a finite set $C$ uses only safe classes and
$\rho_{m'}(C;r)\leq M$ for every $r$, then
$\rho_{m'}(S\cup C;r)\leq K$ for every $r$.
\end{lemma}

\begin{proof}
Two unsafe classes in the same class modulo $m$ would contain at least
\[
 2(K-M+1)=1570>K
\]
elements of $S$. In a safe class, the union contains at most
$(K-M)+M=K$ elements. An unsafe class receives no element of $C$, and
its old count is bounded by the count of its parent class modulo $m$.
\end{proof}

At stage $k$, safety for the $A$-component is defined from $\PA_k$ modulo
$q_{k+1}$. Safety for the $B$-component is defined from $\PB_k$ modulo
$p_{k+1}$. Thus every class modulo $q_k$ has at most one unsafe child
among its three classes modulo $q_{k+1}$, and every class modulo $p_k$
has at most one unsafe child among its $d_k$ classes modulo $p_{k+1}$.

\section{Construction of a block}

Assume that the earlier blocks have been constructed, satisfy
\eqref{eq:invariant}, and are pairwise disjoint within each component.
Throughout this section abbreviate $p=p_k$ and $q=q_k$.

\subsection{Separating the blocks}

We choose integers
\begin{equation}\label{eq:anchors}
 U_k=p^2+\alpha_k,\quad 0\leq\alpha_k<p,
 \qquad
 V_k=p^2+\beta_k,\quad 0\leq\beta_k<q.
\end{equation}
Write $U=U_k$ and $V=V_k$. The candidate sets are
\begin{align}
 \cA_k&=\{U+pX+sq:0\leq X<Lq,\ 0\leq s<3\},\label{eq:Acandidates}\\
 \cB_k&=\{V+qY+up:0\leq Y<Lp,\ 0\leq u<2\}.
 \label{eq:Bcandidates}
\end{align}
All parameters in these formulas are integers.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:anchors}
The anchors in \eqref{eq:anchors} can be chosen so that
$\cA_k\cap A_j=\varnothing$ and $\cB_k\cap B_j=\varnothing$ for every
$3\leq j<k$.
\end{lemma}

\begin{proof}
For each earlier $j$, impose
\begin{align}
 U+sq&\not\equiv U_j+s'q_j\pmod{p_j}
 &&(0\leq s,s'<3),\label{eq:Aavoid}\\
 V+up&\not\equiv V_j+u'p_j\pmod{q_j}
 &&(0\leq u,u'<2).\label{eq:Bavoid}
\end{align}
Each condition in \eqref{eq:Aavoid} excludes one residue class for
$\alpha_k$ modulo $p_j$. Because $p_j\mid p$, this removes exactly a
fraction $1/p_j$ of its $p$ possible values. Also,
\[
 9\sum_{j=3}^{k-1}\frac1{p_j}
 \leq \frac9{32}\sum_{h=0}^{\infty}2^{-h}
 =\frac9{16}<1.
\]
The union of the excluded choices therefore has size less than $p$.
Similarly, the excluded fraction of the $q$ possible values of $\beta_k$
is at most
\[
 4\sum_{j=3}^{k-1}\frac1{q_j}
 \leq 4\sum_{j=3}^{\infty}3^{-j}
 =\frac29<1.
\]
Both anchors exist.

A point of $\cA_k$ is congruent to $U+sq$ modulo $p_j$, since
$p_j\mid p$. Every point of $A_j\subseteq\cA_j$ is congruent to
$U_j+s'q_j$ for some $s'$. Thus \eqref{eq:Aavoid} gives the required
disjointness on the $A$-side. The divisibility $q_j\mid q$ and
\eqref{eq:Bavoid} give the same conclusion on the $B$-side.
\end{proof}

The parameters within each candidate set are unique. Indeed, an equality
between two expressions in \eqref{eq:Acandidates}, reduced modulo $p$,
gives $p\mid(s-s')q$. Coprimality and $|s-s'|\leq2<p$ imply $s=s'$,
and then $X=X'$. On the $B$-side, reduction modulo $q$ gives
$q\mid(u-u')p$, whence $u=u'$ and $Y=Y'$.

Every candidate satisfies
\begin{equation}\label{eq:blockrange}
 p^2\leq z\leq263p^2.
\end{equation}
For the upper bound in \eqref{eq:Acandidates}, use $q<p$ and $p\geq32$
to obtain
\[
 U+pX+sq<p^2+p+Lpq+2q
 <(L+1)p^2+3p\leq(L+2)p^2=263p^2.
\]
The $B$-bound follows from
$V+qY+up<p^2+q+Lpq+p<(L+1)p^2+2p\leq263p^2$.

\subsection{Selection and matching}

Only safe candidates will be retained. This suffices to preserve the next
instance of \eqref{eq:invariant}. For a fixed $s$ and a fixed residue
modulo $q$, exactly $L$ indices $0\leq X<Lq$ give that residue, because
$p$ is invertible modulo $q$. Consequently
\[
 \rho_q(\cA_k;r)\leq3L=M.
\]
Every class modulo $q_{k+1}$ is contained in a class modulo $q$, so its
candidate count is also at most $M$. Likewise
$\rho_p(\cB_k;r)\leq2L\leq M$, which bounds every candidate count
modulo $p_{k+1}$. Lemma~\ref{lem:safety} now applies to any subsets of
the safe candidates.

The choice of those subsets is arranged to give a close matching.
For an integer $0\leq x<q$, put
\[
 Y_x=\{y\in\Z:0\leq y<p,\ \lfloor qy/p\rfloor=x\},\qquad d_x=|Y_x|.
\]
The interval description
\begin{equation}\label{eq:groupinterval}
 \frac{px}{q}\leq y<\frac{p(x+1)}q
\end{equation}
shows that
\begin{equation}\label{eq:groupsize}
 1\leq d_x\leq2.
\end{equation}
Indeed, the half-open interval in \eqref{eq:groupinterval} has length
$p/q\in(1,2)$ and lies in $[0,p]$.

For integers $0\leq t\leq H$ and $0\leq x<q$, form the two stocks
\begin{align*}
 S^A_{x,t}&=\{U+p(x+qt)+sq:0\leq s<3\},\\
 S^B_{x,t}&=\{V+q(y+pt)+up:y\in Y_x,\ 0\leq u<2\}.
\end{align*}
Let $T^A_{x,t}$ and $T^B_{x,t}$ denote their safe subsets.
The three $A$-points occupy the three different children of one class
modulo $q$. Hence $|T^A_{x,t}|\geq2$. For each $y\in Y_x$, the two
$B$-points occupy different children of one class modulo $p$, because
$p_{k+1}\geq2p$. At least one is safe. Parameter uniqueness gives
\begin{equation}\label{eq:safestock}
 |T^A_{x,t}|\geq2\geq d_x,\qquad |T^B_{x,t}|\geq d_x.
\end{equation}

The mandatory points in each stock are its safe unshifted points, obtained
by setting $s=0$ or $u=0$. Their counts, say $m_A$ and $m_B$, satisfy
$m_A\leq1$ and $m_B\leq d_x$. Set $r=\max(m_A,m_B)$.
By \eqref{eq:safestock}, on each side we can choose exactly $r$ safe
points containing all its mandatory points. Match the two chosen subsets
by any bijection.

Let $A_k$ and $B_k$ be the unions of these choices over all $(x,t)$.
The uniqueness of $X=x+qt$ and $Y=y+pt$, together with parameter
uniqueness, makes the stocks pairwise disjoint on each side. We have
therefore constructed finite sets and a bijection
\begin{equation}\label{eq:localbijection}
 f_k:A_k\longrightarrow B_k.
\end{equation}
Every safe unshifted point in \eqref{eq:Acandidates} or
\eqref{eq:Bcandidates} belongs to the corresponding selected set.

\begin{proposition}\label{prop:block}
The sets $A_k,B_k$ are disjoint from the preceding blocks in their
respective components. They satisfy \eqref{eq:blockrange}, and
$\PA_k\cup A_k$, $\PB_k\cup B_k$ satisfy \eqref{eq:invariant} with
$k$ replaced by $k+1$. Moreover,
\begin{equation}\label{eq:localdistance}
 |a-f_k(a)|\leq5p_k\qquad(a\in A_k).
\end{equation}
\end{proposition}

\begin{proof}
Disjointness follows from Lemma~\ref{lem:anchors}, and the range bound
holds for all candidates. The residue bounds follow from the safety
argument above.

For points in one matched group, the term $pqt$ cancels and their
difference is
\[
 (U-V)+(px-qy)+sq-up.
\]
We have $|U-V|<p$, $0\leq qy-px<p$, $sq\leq2q<2p$, and $up\leq p$.
The triangle inequality proves \eqref{eq:localdistance}.
\end{proof}

\section{Coverage of each scale interval}

\begin{lemma}\label{lem:coefficients}
Suppose $U,V$ satisfy \eqref{eq:anchors} and $n$ is an integer with
$16p^2\leq n\leq256p^2$. There are integers
$0\leq x<q$, $0\leq y<p$, and $12\leq R\leq507$ such that
\begin{equation}\label{eq:decompose}
 n=U+V+px+qy+pqR.
\end{equation}
\end{lemma}

\begin{proof}
Coprimality gives unique $x$ and $y$ in the stated ranges satisfying
\[
 px\equiv n-U-V\pmod q,\qquad
 qy\equiv n-U-V\pmod p.
\]
Thus $n-U-V-px-qy$ is divisible by $pq$. Put
$S=U+V+px+qy$. The parameter ranges imply
\begin{equation}\label{eq:Sbounds}
 2p^2\leq S\leq2p^2+2pq-2.
\end{equation}
In particular, $S<n$, so $R=(n-S)/(pq)$ is a nonnegative integer.
If $R\leq11$, then
\[
 n\leq2p^2+13pq-2<15p^2,
\]
contrary to $n\geq16p^2$. If $R\geq508$, then $p<2q$ gives
\[
 n\geq2p^2+508pq>256p^2.
\]
This proves the bounds on $R$.
\end{proof}

\Needspace{7\baselineskip}
\begin{proposition}\label{prop:coverage}
Every integer in $[16p_k^2,256p_k^2]$ belongs to $A_k+B_k$.
\end{proposition}

\begin{proof}
Use Lemma~\ref{lem:coefficients}, and consider
\begin{align*}
 a(t)&=U+p(x+qt),\\
 b(t)&=V+q\bigl(y+p(R-t)\bigr),
\end{align*}
where $t$ ranges over the integer interval
\begin{equation}\label{eq:phaseinterval}
 I=[\max(0,R-H),\min(H,R)]\cap\Z.
\end{equation}
Both $t$ and $R-t$ lie between $0$ and $H$. The bounds
$12\leq R\leq507$ show that $I$ contains at least thirteen consecutive
integers.

All the $a(t)$ lie in a single class modulo $q$. Modulo $3q$, changing
$t$ by one changes $a(t)$ by $pq$. Since $p$ is relatively prime to $3$,
the three residues of $t$ modulo $3$ give the three different child
classes. Lemma~\ref{lem:safety} implies that at most one residue of $t$
modulo $3$ makes $a(t)$ unsafe.

Write $p_{k+1}=d_kp$ with $d_k\in\{2,4\}$. All the $b(t)$ lie in one
class modulo $p$. Changing $t$ by one changes $b(t)$ by $-pq$, and
$q$ is relatively prime to $d_k$. The residues of $t$ modulo $d_k$
therefore give the different child classes. At most one of those residues
makes $b(t)$ unsafe.

In any thirteen consecutive integers, a fixed residue modulo $3$
occurs at most five times, and a fixed residue modulo $d_k$ occurs at
most seven times. At most twelve positions are excluded. Choose a
remaining $t\in I$. Then $a(t)$ and $b(t)$ are safe unshifted candidates,
so both were retained. Finally \eqref{eq:decompose} gives
$a(t)+b(t)=n$.
\end{proof}

\section{The infinite sets and their representation function}

Start at $k=3$ with empty preceding unions, which satisfy
\eqref{eq:invariant}. Lemma~\ref{lem:anchors} and
Proposition~\ref{prop:block} allow the construction to continue for every
$k\geq3$. Define
\begin{equation}\label{eq:unions}
 A=\bigcup_{k\geq3}A_k,\qquad B=\bigcup_{k\geq3}B_k.
\end{equation}
Proposition~\ref{prop:coverage} makes each block nonempty. Disjointness
within each component therefore makes both unions infinite. All their
elements are positive by \eqref{eq:blockrange}.

The intervals covered in Proposition~\ref{prop:coverage} overlap, since
\[
 16p_{k+1}^2\leq16(4p_k)^2=256p_k^2.
\]
Their endpoints tend to infinity. Their first lower endpoint is
$16p_3^2=16\cdot32^2=16384$, which proves \eqref{eq:cover}.

\begin{lemma}\label{lem:maximalscales}
For any positive integer $n$, at most five indices $j\geq3$ satisfy
\begin{equation}\label{eq:eligible}
 p_j^2\leq n\leq526p_j^2.
\end{equation}
\end{lemma}

\begin{proof}
Successive values of $p_j^2$ increase by a factor of at least four.
If six indices $j_0<\cdots<j_5$ satisfied \eqref{eq:eligible}, then
\[
 1024p_{j_0}^2=4^5p_{j_0}^2
 \leq p_{j_5}^2\leq n\leq526p_{j_0}^2,
\]
which is impossible.
\end{proof}

\begin{proposition}\label{prop:representations}
The sets in \eqref{eq:unions} satisfy $\rAB(n)\leq47005$ for every
$n\in\Z$.
\end{proposition}

\begin{proof}
There are no representations when $n\leq0$, so let $n>0$. Each
representation $n=a+b$ has unique block indices $i,j$ with
$a\in A_i$ and $b\in B_j$. Put $\ell=\max(i,j)$. Monotonicity of the
scales and \eqref{eq:blockrange} give
\[
 p_\ell^2\leq n\leq526p_\ell^2.
\]
Lemma~\ref{lem:maximalscales} leaves at most five possibilities for
$\ell$.

Fix one such $\ell$, and abbreviate $p=p_\ell$, $q=q_\ell$,
$U=U_\ell$, $V=V_\ell$. Representations with maximal index $\ell$
fall into the following three disjoint cases.

\smallskip
\noindent\emph{The $A$-point lies in $A_\ell$ and the $B$-point lies
in $\PB_\ell$.}
The $A$-point belongs to one of the three residues $U+sq$ modulo $p$.
For a fixed $s$, its partner belongs to the residue $n-U-sq$ modulo
$p$. The invariant \eqref{eq:invariant} bounds the number of such partners
in the entire set $\PB_\ell$ by $K$. Each partner determines the
$A$-point uniquely, giving at most $3K$ representations.

\smallskip
\noindent\emph{The $B$-point lies in $B_\ell$ and the $A$-point lies
in $\PA_\ell$.}
There are two possible residues $V+up$ modulo $q$ for the $B$-point.
The same argument, using the $A$-side of \eqref{eq:invariant}, gives
at most $2K$ representations.

\smallskip
\noindent\emph{Both points lie in block $\ell$.}
Fix their shifts $0\leq s<3$ and $0\leq u<2$. The remaining equation is
\[
 pX+qY=n-U-V-sq-up.
\]
Modulo $q$, this determines $X$ uniquely as a residue class. Among the
$Lq$ indices $0\leq X<Lq$, that class contains $L$ choices. Each choice
determines at most one $Y$. The six shift pairs therefore contribute
at most $6L$ representations.

\smallskip
Summing first over the three cases and then over the eligible maximal
indices yields
\[
 \rAB(n)\leq5(3K+2K+6L)
 =5\bigl(5\cdot1567+6\cdot261\bigr)=47005.
\]
\end{proof}

\section{Increasing enumerations}

The block bijections \eqref{eq:localbijection} combine to a bijection
$f:A\to B$, because the blocks are disjoint within each component.
For $a\in A_k$, both $a$ and $f(a)$ are at least $p_k^2$.
Equation~\eqref{eq:localdistance} thus gives
\begin{equation}\label{eq:globalmatching}
 |a-f(a)|\leq5\sqrt a,\qquad
 |a-f(a)|\leq5\sqrt{f(a)}.
\end{equation}

\begin{lemma}\label{lem:ordering}
Suppose infinite sets $A,B\subseteq\N$ admit a bijection satisfying
\eqref{eq:globalmatching}. Their increasing enumerations satisfy
$|a_i-b_i|\leq5\sqrt{b_i}$ for every $i\geq1$.
\end{lemma}

\begin{proof}
The images of $a_1,\ldots,a_i$ are $i$ distinct points of $B$.
Each is at most $a_i+5\sqrt{a_i}$, since the function
$x\mapsto x+5\sqrt x$ is increasing. Hence
\[
 b_i\leq a_i+5\sqrt{a_i}.
\]
Apply the same argument to $f^{-1}$ to obtain
$a_i\leq b_i+5\sqrt{b_i}$. If $a_i\leq b_i$, the first inequality
gives $b_i-a_i\leq5\sqrt{a_i}\leq5\sqrt{b_i}$.
If $a_i>b_i$, the second gives the required bound directly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The construction in Section~5 gives infinite positive sets satisfying
\eqref{eq:cover}. Proposition~\ref{prop:representations} proves
\eqref{eq:bound}, and Lemma~\ref{lem:ordering} proves \eqref{eq:rank}.
Since $b_i\to\infty$,
\[
 \left|\frac{a_i}{b_i}-1\right|\leq\frac5{\sqrt{b_i}}
 \longrightarrow0.
\]
The representation function has finite upper limit, which disproves
\eqref{eq:question}.
\end{proof}

\Needspace{22\baselineskip}
\section{The everywhere-covering formulation}

The same construction also gives a counterexample when the covering
condition is imposed on every nonnegative integer, with zero allowed in
the summand sets.

\begin{corollary}\label{cor:everywhere}
There are infinite sets $A^*,B^*\subseteq\Nzero$ with
$A^*+B^*=\Nzero$, whose increasing enumerations satisfy
$a_i^*/b_i^*\to1$ and whose ordered representation function is uniformly
bounded.
\end{corollary}

\begin{proof}
Let $A,B$ be the sets in Theorem~\ref{thm:main} and put $N=16384$.
The complement of $B$ in $\Nzero$ is infinite. Otherwise, for any
$47006$ distinct elements $a$ of $A$, every sufficiently large $n$ would
have $n-a\in B$ for all of them. This would give
$\rAB(n)\geq47006$, contradicting \eqref{eq:bound}.

Set $F=\{0,\ldots,N-1\}\setminus A$ and $m=|F|$.
We have $m\geq1$ because $0\notin A$. Choose a set
$G\subseteq\Nzero\setminus B$ with $0\in G$ and $|G|=m$, and put
$A^*=A\cup F$, $B^*=B\cup G$. Every $n<N$ is represented by $n+0$,
and every $n\geq N$ retains an original representation.

For a fixed target, the representations using an element of $F$ number
at most $m$, and those using an element of $G$ number at most $m$.
Thus $r_{A^*,B^*}(n)\leq47005+2m$. Beyond the finitely many added
elements, the increasing enumerations are
$a_i^*=a_{i-m}$ and $b_i^*=b_{i-m}$. Their ratio therefore tends to one.
\end{proof}

\section*{Acknowledgments}

The authors acknowledge assistance from OpenAI's artificial intelligence
systems in developing the construction and preparing and checking the
exposition.

\end{document}